\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.07in,top=1.02in,bottom=1.05in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo,microtype,booktabs,xcolor,fancyhdr,tikz,hyperref}
\definecolor{navy}{HTML}{133450}
\definecolor{pine}{HTML}{006A63}
\definecolor{clay}{HTML}{963B20}
\definecolor{graytext}{HTML}{465768}
\hypersetup{colorlinks=true,linkcolor=navy,citecolor=pine,urlcolor=pine,
pdfauthor={Kunal Tyagi},pdftitle={Integrating semialgebraic functions in polynomial bit time},
pdfsubject={Uniform integration in fixed dimension and nonconvex Gibbs measures}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\smallhead}[1]{\par\smallskip\noindent{\color{pine}\textbf{#1}}\enspace}
\newcommand{\R}{\mathbb R}

\newcommand{\nm}[1]{\lVert #1\rVert}

\newcommand{\ud}{\mathrm{d}}

\begin{document}

\thispagestyle{empty}
\begin{center}
{\color{navy}\LARGE\bfseries Integrating semialgebraic functions\\[.12em] in polynomial bit time\par}
\vspace{.55em}
{\large Uniform approximation in fixed dimension and nonconvex Gibbs measures\par}
\vspace{.5em}
{\small Kunal Tyagi\quad\href{mailto:hello.jay.tyagi@gmail.com}{hello.jay.tyagi@gmail.com}\quad 1 January 2027}
\end{center}

\begin{abstract}
Fix the dimension. We give a deterministic algorithm for integrating a bounded function presented by a Boolean formula for its semialgebraic graph. Its bit cost is polynomial jointly in the dense input length and the number of requested bits. With a fixed number of real parameters the output is a list of bounded semialgebraic functions whose sum approximates the integral uniformly, including at fibers where the defining equations degenerate. The proof partitions one coordinate by monotonicity of a single high derivative. A finite difference gives control on panels of relative size, and each integrated Taylor polynomial uses only one implicit root. Keeping the panels separate permits recursive elimination. For encoded instances we also compute log partition functions and signed Gibbs expectations for bounded semialgebraic energies on arbitrary semialgebraic supports of positive volume. The cost depends on the bit length of the energy bound even when the distribution has separated modes. We illustrate the distinction between a large energy and a large description by giving a streaming application to nonconvex Bayesian prediction.
\end{abstract}

\section{An approximation that survives another integration}

In a sequence of inference problems, both the coefficients and the degree of the polynomial describing a density can change at every step. A guarantee for increasing precision on a fixed instance then leaves a basic cost unaccounted for. We study the joint bit cost. The central difficulty is already present for volume. A slice of a set given by polynomial inequalities can have transcendental volume, and approximating every slice independently leaves a continuum of problems.

Our intermediate representation is a finite sum. Every summand has a short graph, can be integrated again by the same rule, and remains bounded on exceptional fibers. Forming the graph of the sum could destroy these properties. This distinction lets us use exact real algebraic computation only on small pieces.

\smallhead{Representation.}
Write $I=[0,1]$. An input of length $S$ specifies a Boolean combination of signs of rational polynomials, with the polynomials written densely and coefficients in binary. Charging additionally for the numerical degrees suffices for sparse lists. We clear positive denominators separately in each atomic comparison, preserving the sign and the Boolean structure. In fixed dimension their products have polynomial bit length. For a graph we require that, after domain and range restrictions are included, there is exactly one output at each input. This is a promise that can also be checked by quantifier elimination. Precision $B\ge1$ is charged at cost $B$. All integrals use Lebesgue measure.

\begin{theorem}[Uniform integration]\label{t:int}
Fix $p,d\ge0$. Given the graph of $g:\R^p\times I^d\to[-1,1]$, in $(S+B+2)^{O_{p,d}(1)}$ deterministic bit operations one can produce quantifier-free graphs of $h_1,\ldots,h_N:\R^p\to[-1,1]$ such that
\begin{equation}\label{e:uniform}
 \sup_{u\in\R^p}
 \left|\int_{I^d}g(u,x)\,\ud x-\sum_{i=1}^N h_i(u)\right|\le 2^{-B}.
\end{equation}
The same bound on cost covers the entire output length. With no parameters one can return a dyadic answer to the same absolute tolerance. Rational parameters supplied later can be evaluated with their bit lengths charged additionally.
\end{theorem}

The statement permits every Boolean combination of strict and weak inequalities, arbitrary jumps, and graph equations with multiple roots. In particular it gives the volume of any semialgebraic subset of the unit cube via its indicator. A rational box and a known binary bound on the integrand reduce to this case by affine scaling and a logarithmic increase in precision. A restricted semialgebraic parameter domain can be extended by zero. Uniformity in \eqref{e:uniform} is a symbolic assertion. A discontinuous function need not be evaluable at an arbitrary parameter given by an approximation oracle.

\begin{theorem}[Gibbs integrals]\label{t:gibbs}
Fix $d\ge1$. Let $E\subset I^d$ be semialgebraic, and let $f,\psi$ be given by semialgebraic graphs on $E$, with $|f|\le A$, $|\psi|\le1$ and rational $A\ge1$. Include the binary length of $A$ in $S$. In deterministic bit time polynomial in $S+B$ one can detect zero volume and, otherwise, approximate both
\[
 \log Z,\qquad Z^{-1}\int_E\psi(x)e^{f(x)}\,\ud x,\qquad
 Z=\int_E e^{f(x)}\,\ud x
\]
to absolute error $2^{-B}$.
\end{theorem}

Here all coefficients are encoded. A uniform guarantee for the logarithm over real free parameters would need additional hypotheses. With zero energy on $[0,u]$, $\log Z=\log u$ diverges at zero. Even on the full cube, outputting $Z$ in ordinary binary notation for $f\equiv 2^k$ could require exponentially many bits in $k$. The logarithm avoids this problem.

\subsection{Relation to previous algorithms}

Cho, Park and Ziegler \cite{cpz} study rigorous computation of periods. Lairez, Mezzarobba and Safey El Din \cite[Theorem 1]{lms} give almost linear bit cost in precision for a compact basic semialgebraic set when its defining polynomials are fixed. Their discussion of arithmetic costs for algebraic steps is separate from that precision theorem. Ramesh and Weiss \cite{rw} study exact volumes for semialgebraic convex bodies. Our bound sacrifices the nearly linear precision dependence in \cite{lms}. Its purpose is uniformity as the entire graph varies, including a symbolic approximation with free parameters.

Recursive quadrature for domains specified by polynomials has a substantial numerical literature. Saye \cite{saye} treats implicit multicomponent geometry, and Bruin, Disney-Hogg and Gao \cite{bdg} give rigorous integration of algebraic functions along segments. An important geometric precedent for our derivative cut is the work of Binyamini and Novikov \cite[Lemma 9]{bn}, and of Novikov and Zak \cite{nz}, on the Yomdin--Gromov lemma. See also recent effective parameterization results \cite{bcn,carmon}. We use the established high-derivative monotonicity idea with a direct finite difference from a value bound. Our accounting concerns the binary length of each exact panel graph and of its descendants when the differentiation order grows with the requested accuracy. The argument does not rely on a bound for numerical root separation or a general quantitative parameterization theorem.

\section{Reducing one variable}\label{s:one}

Write $v$ for all surviving variables and $y$ for the coordinate to integrate. The domain of $v$ can be restricted to a product of cubes and unrestricted axes. We extend graphs by zero outside the prescribed domain if necessary.

\smallhead{Algebraic tools.}
We use two standard facts. First, with a fixed total number of free and bound real variables, first-order formulas over ordered real fields admit polynomial-bit-time quantifier elimination \cite{ren,aow}. The output has polynomial length, degree and coefficient bit sizes in our model. Second, the number of realizable sign conditions of $s$ polynomials of degree at most $D$ in fixed dimension is polynomial in $s+D$ \cite{bpr}. Bounds on arithmetic operations alone would be insufficient for the first fact. In what follows each use of elimination introduces only a bounded number of real variables independently of the order of differentiation.

\begin{lemma}[Cutting the fibers]\label{l:cut}
Given the graph of $g(v,y)$ and $m\ge1$, one can construct polynomially many sign formulas in $(v,y)$ in time polynomial in $S+m$ at fixed dimension. For each fixed $v$ they partition $I$ into intervals, allowing empty sets and singletons. On the interior of each positive-length interval the function $g(v,\cdot)$ is analytic and its $m$th derivative is monotone. For each such formula one can specify a single polynomial $P(v,y,z)$ that satisfies $P=0$, $P_z\ne0$ at every interior graph point of every positive-length fiber of that formula.
\end{lemma}

\begin{proof}
Conjoin the graph bounds $-1\le z\le1$ explicitly. At any graph point, some atom polynomial $A(v,y,Z)$ is a nonzero polynomial in $Z$ after specialization and vanishes at $Z=z$. Otherwise every sign would be constant in a neighborhood of $z$, contradicting uniqueness. For a root of multiplicity $j+1$, $P=\partial_z^j A$ has the desired properties there. Take all candidates of orders $0,\ldots,\deg_z A-1$ for every atom with positive $z$-degree.

For each candidate put
\begin{equation}\label{e:jet}
 \mathcal D=P_z\partial_y-P_y\partial_z,\qquad Q_1=-P_y,\qquad
 Q_{k+1}=P_z\mathcal D Q_k-(2k-1)Q_k\mathcal D P_z .
\end{equation}
On a simple implicit branch the $k$th derivative is $Q_k/P_z^{2k-1}$, since differentiation on the branch is $\mathcal D/P_z$. The degrees through order $m+1$ are $O((m+1)(1+\deg P))$. For the coefficient norm given by the sum of absolute values, products are submultiplicative and one partial derivative costs at most the degree. Thus a step increases $\max(1,\nm{Q_k}_1)$ by a factor at most a polynomial in $k+1$ and $1+\deg P$ times $\max(1,\nm P_1)^2$. The logarithm grows polynomially, and constructing the candidates by differentiation also has polynomial bit cost. Dense polynomial arithmetic is therefore sufficient.

For each candidate obtain quantifier-free tests in $(v,y)$ for all three signs of each of
\[
 P,\quad \partial_z^kP\ (1\le k\le\deg_zP),\quad Q_{m+1}
\]
at the unique graph value. Each test has one existential block with just the graph variable $z$. The number of tests and their input sizes are polynomial in $S+m$.

Collect all output atom polynomials, together with $y$ and $y-1$, and add all their derivatives in $y$. Enumerate the joint sign vectors realizable with $y\in I$. To do this, extend the list of feasible prefixes one polynomial at a time, testing each of three extensions for feasibility. The sign bound applies to every prefix list in the same fixed dimension. The total work is polynomial.

For fixed $v$, prescribing signs for a polynomial and all its scalar derivatives defines an interval, possibly a point or empty. Indeed, starting with the highest derivative, the next lower derivative is monotone on the interval already selected, so prescribing its sign preserves convexity. This also covers identically zero specializations. Intersecting these intervals proves the partition assertion. Every test above is constant on each part. Choose the first candidate satisfying the two simple-root tests, which depend only on the sign vector. To see continuity on the interior, fix $y_0$ there, put $F(Z)=P(v,y_0,Z)$ and $z_0=g(v,y_0)$. Any subsequential limit $z_*$ of graph values as $y\to y_0$ is a root of $F$ and has the same weak derivative signs as $z_0$, allowing a strict sign to become zero. The set defined by these weak signs for orders one and higher is an interval by the same descending monotonicity argument. On it $F$ is monotone. Two distinct roots there would make $F$ constant between them, contradicting $F'(z_0)\ne0$. Boundedness supplies subsequential limits, all equal to $z_0$. The implicit function theorem now identifies the analytic branch. The signs of $Q_{m+1}$ and $P_z$ now give a constant weak sign of the $(m+1)$st derivative, as required.
\end{proof}

\begin{lemma}[A derivative bound using only values]\label{l:diff}
If $g$ is smooth and bounded in modulus by one on $(a,b)$ and $g^{(m)}$ is monotone, then at $y$ in the interval, with $\delta=\min(y-a,b-y)$,
\[
 |g^{(m)}(y)|\le (4m/\delta)^m .
\]
\end{lemma}
\begin{proof}
If the derivative is nonzero, move in the direction in which it keeps its sign and does not decrease in absolute value. Take $m$ steps of length $h=\delta/(2m)$ in this direction. The $m$th finite difference is bounded in absolute value by $2^m$ by the binomial formula. Up to an overall sign it equals the integral over $[0,h]^m$ of the derivative at the point displaced by $\sigma(t_1+\cdots+t_m)$, where $\sigma\in\{-1,1\}$ is the chosen direction and $t_i\in[0,h]$. Its absolute value is at least $h^m|g^{(m)}(y)|$. At a zero the assertion is immediate.
\end{proof}

\subsection{Integrating a panel as one graph}

For a sign part of positive length let $a,b$ be its infimum and supremum and set $D=b-a$. On the left half use the shells
\[
 [a+2^{-k-1}D,\ a+2^{-k}D],\qquad 1\le k\le m,
\]
and reflect them for the right half. Divide each shell into 32 equal panels. The total omitted length is $2^{-m}D$. For any panel of length $L$ and midpoint $\xi$, every point on the panel has distance at least $32L$ from the nearer endpoint of the original interval. Lemma~\ref{l:diff} bounds the uniform error of the degree-$(m-1)$ Taylor polynomial about $\xi$ by
\[
 \frac{1}{m!}\left(\frac{4m}{32L}\right)^m(L/2)^m
 \le(e/16)^m\le 2^{-m}.
\]
The integral of this polynomial over the panel is
\begin{equation}\label{e:panel}
 H(v)=\sum_{\substack{0\le j<m\\ j\text{ even}}}
 \frac{g^{(j)}(v,\xi)L^{j+1}}{2^j(j+1)!}.
\end{equation}
Here $g^{(0)}$ means the value. In particular $|H(v)|\le (1+2^{-m})L\le1$. The sum of the errors from panels and omissions is at most $2^{1-m}D$. This estimate scales with the \emph{length} of each part, so summing over the entire fiber gives $2^{1-m}$, irrespective of the number and separation of cuts.

\smallhead{The graph calculation.}
For each sign vector, side, shell and panel, set $H(v)=0$ when the part has fewer than two distinct points. This test uses two existential point variables. Otherwise, writing $C(y)$ for the sign part at fixed $v$, impose
\[
 a<b,\qquad \forall y\ \big[(C(y)\Rightarrow a\le y\le b)
 \land (a<y<b\Rightarrow C(y))\big].
\]
Since the part is an interval of positive length, the first implication encloses it and the second fills the interior. These conditions uniquely determine its endpoints regardless of their inclusion. Keep $\xi,L$ as separate bound variables with affine equations in $a,b$ of coefficient bit length $O(m+1)$. Use a single $z=g(v,\xi)$ for every term of \eqref{e:panel}. For $j>0$ insert \eqref{e:jet}. Multiplication by $2^m m!P_z(v,\xi,z)^{2m}$ clears all denominators and this factor is nonzero.

There is just one polynomial equality for the panel value, with a fixed number of auxiliary variables. Before elimination its degree and coefficient bit lengths are polynomial in $S+m$, by the same norm estimate as for \eqref{e:jet}. All powers and sums here can be expanded in that many bit operations at fixed dimension. The active graph uses the existential variables $a,b,\xi,L,z$ followed by the single universal variable $y$. Elimination therefore gives a quantifier-free graph of polynomial length for the whole panel. At no stage do we have to approximate a tiny gap or to subtract numerical values of large derivatives.

\subsection{Finishing the recursion}
\begin{proof}[Proof of Theorem~\ref{t:int}]
For $d=0$ return the graph itself. Otherwise set $m=B+4$, use the preceding construction for the last variable and let $N_1$ be the number of panel graphs, including any inactive panels. If necessary use a single zero graph for an empty list. The first error is at most $2^{-B-3}$, still true after integrating over the remaining unit cube. All graphs are measurable and bounded, so iterated integration is valid. Apply the same procedure independently to each panel graph with
\[
 B'=B+2+\lceil\log_2 N_1\rceil.
\]
The total additional error is at most $2^{-B-2}$. Concatenate the resulting lists. Each call has polynomially many children, and their description lengths and precision budgets are polynomial in the length and precision at the parent. The recursion depth is fixed. Composition gives the stated bit bound.

For a numerical value construct the list at precision $B+1$. For each of the $N$ graphs bisect $[-1,1]$ using exact existential sign queries until the value is known to $2^{-B-2-\lceil\log_2 N\rceil}$. Adding these dyadics proves the numerical claim. Substituting rational parameters before bisection also has polynomial cost.
\end{proof}

\smallhead{Why the list matters.}
Even a sum of distinct square roots can have exponentially large algebraic degree. The construction never introduces one variable per summand into a real elimination problem. The list is suitable for linear operations such as further integration. It carries no promise about the sign of a nearly cancelling sum, or about the cost of a nonlinear transformation of that sum.

\smallhead{Dimension dependence.}
Here is a conservative way to track the exponent without fixing a particular implementation of elimination. Let $Q(r)$ bound the polynomial bit exponent for elimination with at most $r$ real variables, including output size, and $H(r)$ the exponent for the sign-count bound in that dimension. Take both nondecreasing and at least two. At a step with $n$ current input coordinates, the root sign tests use at most $n+1$ variables and the panel graphs at most $n+6$. The sign enumeration uses at most $n$ variables. In particular the dimension in these calls never exceeds $p+d+6$.

For clarity, let $E(n)$ be a one-step exponent bounding the total work, total graph length and number of children, including precision bookkeeping. It can be taken polynomial in $n+6$, $Q(n+6)$ and $H(n+6)$ with absolute degree. Indeed, the dense expansions before and after elimination have at most $(D+1)^{n+6}$ coefficients at degree $D$. Differentiation and the panel powers use polynomially many products at polynomial degree and bit height. The two successive expansions, sign tests, prefix enumeration and panel elimination form a fixed number of polynomial stages. The prefix loop multiplies the number of calls by the list length and sign-count bound, without feeding the eliminated output into the next prefix. Thus the recursion has exponent at most
\[
 (1+Q(p+1))\prod_{j=1}^d (1+E(p+j))
\]
after enlarging $E$ to absorb fixed overheads. Each factor accounts for the number of children as well as the maximum child size. This is an implementation-dependent upper estimate, not a sharp dimension bound.

\smallhead{Integrable singularities.}
Suppose instead that the graph is real-valued and $\int_{I^d}|g(u,x)|^q\,\ud x\le C$ uniformly, for fixed rational $q>1$ and supplied rational $C\ge1$. Take $k=\lceil(B+1+\lceil\log_2 C\rceil)/(q-1)\rceil$. Clipping at $\pm 2^k$ loses at most $C2^{-k(q-1)}\le2^{-B-1}$ in integral. Divide the clipped function by $2^k$ and use Theorem~\ref{t:int} at precision $B+k+1$. Multiplying the additive list by $2^k$ gives the required tolerance with polynomial cost, now with summands bounded by $2^k$. The graph of the clipped function uses one extra elimination variable. Values on a null singular set may be assigned separately.

\section{Exponentials without a conditioning assumption}

A maximum over a set of measure zero can ruin an otherwise natural normalization. For example let $E=I$, $f(0)=2^k$ and $f(x)=0$ elsewhere. Centering at the pointwise maximum produces total mass $\exp(-2^k)$, even though $Z=1$. We need an effective estimate at the essential supremum.

\begin{lemma}[A visible level set]\label{l:mass}
Under the hypotheses of Theorem~\ref{t:gibbs}, in polynomial bit time one can detect zero volume and otherwise find a rational $c$ and an integer $D$ of polynomial \emph{value} in the input length such that
\[
 f\le c\ \text{almost everywhere on } E,\qquad 2^{-D}\le e^{-c} Z\le 1 .
\]
\end{lemma}
\begin{proof}
A semialgebraic set has positive volume exactly when its interior is nonempty, by cell decomposition. The existence of an open cube of positive radius in the set is a fixed-variable first-order statement. For $E_t$ one can quantify the center and radius existentially and then universally quantify the point and graph value, requiring $f(x)>t$ by implication from the graph on the cube. Totality on $E$ makes this equivalent to the containment test. Apply this test to $E$, then to $E_t=\{x\in E:f(x)>t\}$. Bisecting from $-A-1$ to $A$ until the interval has length at most one gives an upper endpoint $c$ for the essential supremum, with $E_{c-2}$ of positive volume.

Eliminate quantifiers to obtain a formula in $r$ saying $0<r<1$ and some open cube of half-side $r$ is contained in $E_{c-2}$. It holds for all sufficiently small positive $r$. Let $H\ge1$ bound the absolute integer coefficients of the resulting polynomials after clearing denominators. For each nonzero polynomial, strip powers of $r$ and apply the Cauchy root bound to its reversal. Every nonzero root has modulus at least $(1+H)^{-1}$. Thus all signs are fixed on $(0,(1+H)^{-1})$, even if some polynomials are identically zero. The test holds for $r=2^{-q}$ with $q=\lceil\log_2(1+H)\rceil+2$. This integer is polynomially bounded by the output length of elimination. Consequently
\[
 e^{-c} Z\ge e^{-2} (2^{1-q})^d\ge 2^{-dq-3}.
\]
The upper estimate follows from the almost everywhere bound on a set of volume at most one.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:gibbs}]
Write $Z'=e^{-c}Z$ and $N'=e^{-c}\int_E\psi e^f$. This is a mathematical scaling only. In both integrals use $s=\min(0,f-c)$, which agrees with $f-c$ almost everywhere. Put $T=D+B+12$ and $M=6T$. Approximate $e^s$ by zero for $s<-T$ and, otherwise, by
\[
 \max\left(0,\min\left(1,\sum_{j=0}^{M-1}\frac{s^j}{j!}\right)\right).
\]
The uniform error is at most $2^{-T}$ by the tail bound and $T^M/M!\le(e/6)^M$. The clipping gives a pointwise bound even at exceptional values. Both this approximation and its product with $\psi$, extended by zero off $E$, have polynomial-length graphs by fixed-variable elimination. Only one variable is needed for the argument of the entire polynomial.

Use Theorem~\ref{t:int} with $D+B+10$ bits on both graphs. Including truncation, the errors in $\widehat Z',\widehat N'$ are below $\eta=2^{-D-B-8}$. Then $\widehat Z'\ge Z'/2$ and $|N'|\le Z'$, so
\[
 \left|\frac{\widehat N'}{\widehat Z'}-\frac{N'}{Z'}\right|\le4\eta\,2^D,\qquad
 |\log\widehat Z'-\log Z'|\le2\eta\,2^D .
\]
For the log, scale the dyadic into $[1,2)$ by a power of two. Evaluate $\log u$ and $\log 2$ with the series $2\sum_{j\ge0} z^{2j+1}/(2j+1)$ at $z=(u-1)/(u+1)$ and $1/3$, respectively. Since $|z|\le1/3$, $O(B+\log(D+2)+1)$ terms suffice with guard bits for the scaling exponent. Rational arithmetic, adding $c$ and rounding the answers take polynomial bit time.
\end{proof}

A bounded nonnegative semialgebraic base density $\rho\le H_0$ with positive rational bound can be included by adding the coordinate $0\le u\le\rho(x)/H_0$ to the support. Add $\log H_0$ to the log integral. Using this support for the interior test also handles $\rho$ vanishing at every maximizer of $f$. A signed observable with a known larger bound can be rescaled, paying its logarithm in extra digits.

\begin{theorem}[Sampling on a dyadic grid]\label{t:sample}
Under Theorem~\ref{t:gibbs} with positive volume, one can sample a grid cell of side $2^{-b}$ within total variation $2^{-B}$ of the Gibbs cell probabilities in randomized bit time polynomial in $S+b+B$ for fixed $d$. The cell center has a coupling to a Gibbs draw with Euclidean error at most $\sqrt d\,2^{-b-1}$ except with probability at most $2^{-B}$.
\end{theorem}
\begin{proof}
For $b=0$ return the full cube. Otherwise bisect one coordinate at a time for $m=db$ levels, using half-open cells with the outer boundary included. In each child call Theorem~\ref{t:gibbs} on the restricted support. If one has zero volume choose the other. Otherwise approximate the two log masses to $2^{-h}$, where $h=B+\lceil\log_2 m\rceil+4$. The logistic function of their difference gives the conditional probability of the first child, with error at most $2^{-h-1}$ from the log approximations. Saturate at zero or one for differences of magnitude above $2h$, at error at most $2^{-h}$. Else evaluate the exponential of the negative absolute difference by Taylor expansion with $O(h)$ terms and guard bits, then divide and round to a multiple of $2^{-h}$. The additional error is at most $2^{1-h}$. Use $h$ fair bits to draw this dyadic coin.

Each visited cell has positive mass. Coupling the conditional choices while the paths agree gives disagreement probability at most $4m2^{-h}\le2^{-B}$. Agreement puts the exact draw in the returned cell. The restrictions have polynomial description length, and each call centers its own integral. No lower bound on the probability of a visited cell is needed. The total variation claim concerns the discretized law.
\end{proof}

\section{A streaming consequence for Bayesian prediction}

Singular learning theory studies evidence when different parameters induce the same distribution and local quadratic approximations can fail \cite{watanabe}. Here the goal is a finite-sample approximation on each observed path. No local identifiability or nonsingular Hessian is assumed. We give one setting in which uniformity in both degree and height is essential. Suppose $\theta\in I^d$ has the uniform prior. At step $t$ an observed covariate specifies probabilities $p_{t,y}(\theta)$ for $y\in\{0,1\}$. Covariates may depend on the past. We consider the conditional Bayesian forecast with likelihood $\prod_{i<t}p_{i,y_i}(\theta)$ and no additional probability model for the covariates. Fix $a>0$ with $p_{t,y}\ge a$.

Assume the following effective approximation property. Given the row and $b\ge1$, one can produce dyadic polynomials for each $\log p_{t,y}$ to uniform error $2^{-b}$ on a fixed partition into finitely many rational boxes, with cost and dense output length polynomial in $b+\log(t+2)$. Values on box boundaries can follow any fixed convention that preserves the bound. We charge input reading to the same budget. In particular a fixed finite network of affine maps and tanh nonlinearities with a final logistic probability, fixed compact rational parameter and input boxes, and dyadic input of $O(\log(t+2))$ bits satisfies this property.

\begin{corollary}[One-pass log evidence]\label{c:bayes}
For fixed $d$ and the approximation property above, given $B$ one can maintain the cumulative log evidence to absolute error $2^{-B}$ at every time. One can also return both next-label log probabilities to that accuracy and output normalized probabilities incurring at most $2^{-B}$ additional cumulative log loss relative to exact Bayes at \emph{every} horizon. Time and space in bits on row $t$ are polynomial in $B+\log(t+2)$. The computation is deterministic.
\end{corollary}

\begin{proof}
Choose $\delta_t=2^{-B-10}(t+1)^{-2}$. Approximate $\log p_{t,y}$ by $q_{t,y}$ to within $\delta_t$. Store the sum $P_{t-1}$ of the polynomials for previous realized outcomes, separately on each box, padding coefficients by zeros as degrees increase. Each dyadic sum is exact with a common power-of-two denominator and at most logarithmically many extra integer bits. The size of the sum is polynomial in $B+\log(t+2)$ since $d$ is fixed.

Put $\mathcal L(P)=\log\int_{I^d}\exp(P(\theta))\,\ud\theta$. By monotonicity,
$|\mathcal L(P)-\mathcal L(Q)|\le\nm{P-Q}_\infty$.
The cumulative approximation error in the potential is at most $\sum_i\delta_i$. The graphs of $P_{t-1}$ and $P_{t-1}+q_{t,y}$ have polynomial descriptions, with an energy bound $C(t+1)$ for a fixed integer $C$. Theorem~\ref{t:gibbs} computes their log integrals to $\delta_t$ in the claimed bit budget. This gives the evidence and, by subtraction, the two log predictions to the requested tolerance.

For the cumulative comparison use the ideal ratios
\[
 r_{t,y}=\exp\{\mathcal L(P_{t-1}+q_{t,y})-\mathcal L(P_{t-1})\}.
\]
Their sum is between $e^{-\delta_t}$ and $e^{\delta_t}$ by the per-row approximation. Each ratio is bounded below by $ae^{-\delta_t}$. Compute positive dyadics with log errors at most $4\delta_t$ relative to these ratios and normalize by their sum. This needs only bounded-argument exponentials to $O(\log(1/\delta_t))$ bits, by Taylor expansion. The final log forecast differs from $\log r_{t,y}$ by at most $9\delta_t$. Along the realized sequence the ideal log ratios telescope to $\mathcal L(P_n)$ because $\mathcal L(0)=0$. The total discrepancy from exact log evidence is at most $10\sum_t\delta_t<2^{-B}$. This last step avoids summing the persistent approximation error in the posterior separately at every forecast.
\end{proof}

\smallhead{Verifying the approximation property.}
For the network example all activations and logits on the real boxes are bounded by architecture-dependent constants. The same is true of the arguments of exponentials in the identities for tanh and the logarithmic loss. On a fixed bounded real interval the exponential has polynomial approximants of degree $O(b+1)$ to error $2^{-b}$. On any fixed $[c,C]$ with $c>0$, reciprocal and logarithm admit geometric and integrated geometric expansions about a rational point larger than $C$, with the same order of degree. The constant logarithm can be approximated by the series in Section~3. Give the intervals fixed slack and the elementary approximations a fixed number of guard bits. The mean value bound at each stage keeps total error below the target, since the network is fixed. Expanding a fixed number of polynomial compositions keeps degrees polynomial in $b+1$. Coefficient bit sizes grow polynomially too, by submultiplicativity of the coefficient norm and common dyadic denominators. This verifies the claimed bit model without a complex arithmetic oracle.

Polynomial approximate sufficient statistics for generalized linear models were developed in PASS-GLM \cite{pass}. The extra requirements here are evaluation of the resulting nonconvex integrals in the same bit model and a summable, pathwise error for a normalized stream. The polynomial exponent can be large even at moderate fixed dimension. These are resource bounds, with no claim of practical throughput for large networks.

\section{Numerical checks on the panel rule}

The implementation accompanying this paper checks \eqref{e:panel} on explicit partitions. To exercise vanishing and singular fibers let an interval have length $s\in[0,1]$ and coordinate $v\in[0,1]$ after rescaling. Use the integrands $s/(s+v)$ and $\sqrt v$ on the interval, extended by zero elsewhere, with zero contribution for $s=0$. Their exact integrals for $s>0$ are $s^2\log(1+1/s)$ and $2s/3$. Both have monotone derivatives of every positive order in the open interval. The first pole approaches the interval boundary as $s$ decreases.

\begin{center}
\begin{tabular}{rrr}
\toprule
Requested bits & Pole, error divided by $s$ & Square root, error divided by $s$\\
\midrule
4  & $2.93\cdot10^{-3}$ & $2.01\cdot10^{-3}$\\
12 & $1.14\cdot10^{-5}$ & $7.64\cdot10^{-6}$\\
24 & $2.79\cdot10^{-9}$ & $1.86\cdot10^{-9}$\\
40 & $4.26\cdot10^{-14}$ & $2.84\cdot10^{-14}$\\
\bottomrule
\end{tabular}
\end{center}

Entries give the largest observed absolute error per unit length, rounded to three significant figures, over $s=2^{-j}$ for $j=0,2,10,30,90,180,500$. A second check uses $\sqrt{y/x}$ on $0<y<x<1$ and zero elsewhere. Each inner panel becomes a constant times $x$, so its outer Taylor integration is exact apart from trimming. At 32 requested bits, the 2304 inner contributions produced an absolute error of $3.64\cdot10^{-12}$ against $1/3$. The tests use 110-digit decimal arithmetic with analytic derivative recurrences. They check the approximation step on known partitions. They do not implement general quantifier elimination or constitute certified interval computations.

\clearpage
\section{Limits and directions}

Three restrictions play different roles. Fixed dimension controls elimination and recursion depth. An explicit degree charge controls the polynomial arithmetic inside one panel. A bound on the integrand makes discarding a small relative interval safe. A succinct circuit need not give the required dense graph. The moment extension requires a quantitative tail bound. Even with these restrictions the output language matters. Composing a nonlinear map with the list in Theorem~\ref{t:int} could require a simultaneous description of all the roots. An efficient representation closed under a wider collection of operations, or a bound with a practical dimension dependence, would extend the method considerably.

Variable dimension already contains polytope volume, which is as hard as the permanent \cite{df}. For an integral-vertex polytope, triangulation shows that the volume is a multiple of $1/d!$, so sufficiently accurate approximation recovers it by rounding. More directly, for positive integer weights $a_i$ the volume of $\{x\in I^d:\sum_i a_ix_i\le t\}$ is
\[
 \frac{\sum_{J\subseteq[d]}(-1)^{|J|}(t-\sum_{j\in J}a_j)_+^d}{d!\prod_i a_i}
\]
by inclusion and exclusion. At integer thresholds the denominator has polynomial bit length. On each interval between consecutive integers, interpolation at $d+1$ equally spaced rational arguments recovers the leading coefficient. Its jump at an integer counts the signed subsets of that weight after multiplication by the denominator. Adding a common offset larger than the total original weight to each weight isolates a chosen cardinality. This recovers subset counts by polynomially many approximations with polynomial precision.

The additive representation also avoids a degree obstruction. For distinct primes $p_i$, the sum of $\sqrt{p_i}$ has $2^N$ conjugates under independent sign changes, all distinct by linear independence of the square roots. Even a bounded sum obtained by rational rescaling can therefore require exponential degree for a single defining polynomial. This is related to comparisons of sums of square roots. In the panel rule a single evaluation point suffices for all derivatives. A quadrature rule with many nodes would require simultaneous graph values to output one panel graph, although separate summands could avoid that cost.


\begin{thebibliography}{99}\fontsize{9.6}{11.25}\selectfont\setlength{\itemsep}{2pt}\setlength{\parsep}{0pt}
\bibitem{df} M. Dyer and A. Frieze. On the complexity of computing the volume of a polyhedron. SIAM Journal on Computing, 1988. doi:10.1137/0217060.
\bibitem{watanabe} S. Watanabe. Equations of states in singular statistical estimation. \arx{0712.0653}.
\bibitem{aow} S. Almagor, J. Ouaknine and J. Worrell. \href{https://people.mpi-sws.org/~joel/publications/fooq20.pdf}{First-order orbit queries}. Theory of Computing Systems, doi:10.1007/s00224-020-09976-7. Appendix D, Theorem 5.
\bibitem{basu} S. Basu. \href{https://www.math.purdue.edu/~sbasu/raag_survey2011.pdf}{Algorithms in real algebraic geometry. A survey}. \arx{1409.1534}, Section 2.
\bibitem{bpr} S. Basu, R. Pollack and M.-F. Roy. An asymptotically tight bound on the number of semi-algebraically connected components of realizable sign conditions. \arx{math/0603256}.
\bibitem{bcn} G. Binyamini, O. Carmon and D. Novikov. Complex cells in sharply o-minimal structures. \arx{2603.25380}.
\bibitem{bn} G. Binyamini and D. Novikov. The Yomdin--Gromov algebraic lemma revisited. \arx{2009.02082}.
\bibitem{bdg} N. Bruin, L. Disney-Hogg and W. E. Gao. Rigorous numerical integration of algebraic functions. \arx{2208.12377}.
\bibitem{carmon} O. Carmon. Analytically generated sharply o-minimal structures. \arx{2604.06144}.
\bibitem{cpz} J. Cho, S. Park and M. Ziegler. \href{https://junheecho.com/assets/papers/walcom18.pdf}{Computing periods\ldots} WALCOM, LNCS 10755, 132--143, 2018.
\bibitem{pass} J. Huggins, R. P. Adams and T. Broderick. \href{https://proceedings.neurips.cc/paper/2017/hash/07811dc6c422334ce36a09ff5cd6fe71-Abstract.html}{PASS-GLM. Polynomial approximate sufficient statistics for scalable Bayesian GLM inference}. NeurIPS, 2017.
\bibitem{lms} P. Lairez, M. Mezzarobba and M. Safey El Din. Computing the volume of compact semi-algebraic sets. ISSAC, 2019. \arx{1904.11705}.
\bibitem{nz} D. Novikov and B. Zak. Fortifying the Yomdin--Gromov algebraic lemma. \arx{2301.04953}.
\bibitem{rw} L. Ramesh and N. Weiss. Exact volumes of semi-algebraic convex bodies. \arx{2602.04707}.
\bibitem{ren} J. Renegar. \href{https://doi.org/10.1016/S0747-7171(10)80005-7}{On the computational complexity and geometry of the first-order theory of the reals. Part III. Quantifier elimination}. Journal of Symbolic Computation, 1992.
\bibitem{saye} R. I. Saye. High-order quadrature on multi-component domains implicitly defined by multivariate polynomials. \arx{2105.08857}.
\end{thebibliography}
\end{document}